\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\newcommand{\Q}{\mathbb Q}

\newcommand{\PP}{\mathbb P}

\newcommand{\go}[2]{\hyperref[#1]{#2\,\ref*{#1}}}
\newcommand{\proofat}[1]{\hyperref[#1]{proof}}

\newcommand{\BB}{\mathcal B}
\newcommand{\DD}{\mathcal D}
\newcommand{\VV}{\mathcal V}
\newcommand{\TT}{\mathcal T}
\newcommand{\HH}{\mathrm H}

\title[Perfect cuboids and the Hasse principle]{Perfect cuboids with perfect reciprocals\\
and failures of the Hasse principle}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdftitle={Perfect cuboids with perfect reciprocals and failures of the Hasse principle}}
\hypersetup{pdftitle={Perfect cuboids with perfect reciprocals and failures of the Hasse principle},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
We construct a Zariski dense set of perfect cuboids whose reciprocals
are also perfect over totally real biquadratic fields. The fields
can be successively linearly disjoint and split completely at any
prescribed finite set of primes. The original cuboids need only
quadratic fields. On the surface parametrizing both cuboids,
every curve meeting the open set has geometric genus at least two,
by a ramification calculation and Sato's classification.

For a family of smooth projective surfaces of general type obtained
from these cuboids, the number of everywhere locally soluble rational
parameters of height at most $B$ is asymptotic to
$C B^2/(\log B)^{3/2}$ with $C>0$. Every one violates the Hasse
principle over the rationals. Over any number field with a real
embedding we determine the logarithmic exponent, and the proportion
of failures among locally soluble parameters tends to one.
The global count is bounded or asymptotic to $cB$ or
$c(\log B)^{r/2}$ for a positive elliptic curve rank $r$.
The local count uses a theorem of Loughran and Matthiesen.
\end{abstract}
\maketitle
{\small\tableofcontents}
\par\medskip
\noindent{\large\bfseries Results and proofs}\par\smallskip
{\small\setlength{\tabcolsep}{4pt}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}Xp{.155\linewidth}@{}}
\toprule
\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
Reciprocal pairs & Dense points of degree four with prescribed splitting and disjointness &\go{thm:degrees}{Thm.}\\
Real place of $K$ & Asymptotic count of locally soluble parameters and density one of Hasse failures for $T_t$ &\go{sec:count}{\S}, \go{sec:global}{\S}\\
Globally soluble parameters & Linear, a power of the logarithm or bounded &\go{thm:globalcount}{Thm.}\\
Original cuboid surface & Branching over each nondegenerate elliptic curve &\go{sec:curves}{\S}\\
Either family & General type and bounded multiplicity in a geometric birational class &\go{thm:models}{Thm.}\\
Odd place of large residue order & Three excluded residue classes when $-1$ is nonsquare &\go{lem:places}{Lem.}\\
Small nonzero $t$ & Dense points over disjoint split extensions of degrees eight and sixteen &\go{thm:degrees}{Thm.}\\
\bottomrule
\end{tabularx}}
\medskip
\section{Two body diagonals}

A cuboid is \emph{perfect} over a field if its edges, face
diagonals and body diagonal have nonzero lengths in the field.
We take signed square roots and work up to common scaling.
For edge lengths $x,y,w$ the reciprocal cuboid has edge lengths
$1/x,1/y,1/w$, or equivalently $yw,wx,xy$.
Its face diagonals are already present. For example the first
two edges of the latter model have diagonal $w\sqrt{x^2+y^2}$.

Normalize the first body diagonal to one and put
\begin{equation}\label{eq:box}
 X=x^2,\quad Y=y^2,\quad W=w^2=1-X-Y,\quad Z=XY+YW+WX.
\end{equation}
The second body diagonal in the scaled model is $\sqrt Z$.
Let $\BB$ be the surface obtained by adjoining the square roots of
\[
            X,\quad Y,\quad W,\quad 1-X,\quad 1-Y,\quad X+Y
\]
to the plane, omitting their zeros. Let $\DD$ adjoin also $\sqrt Z$,
omitting $Z=0$. All our surfaces are defined over $\Q$.

\begin{maintheorem}\label{main:boxes}
For any finite set of rational primes, $\DD$ has a Zariski dense
sequence of points whose fields of definition are successively
linearly disjoint totally real biquadratic fields split completely at
these primes. Their images on $\BB$ have degree two. One can take
the squared edges rational and all three face diagonals rational.
\end{maintheorem}

For example, take
\[
  x=\frac35,\qquad y=\frac{360}{481},\qquad
  w=\frac{28\sqrt{589}}{2405}.
\]
The three face diagonals are $4/5,319/481,2307/2405$.
For the scaled reciprocal the body diagonal is
$12\sqrt{63917872321}/5784025$. These two quadratic fields
are distinct.
\newpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \h/\xx/\yy/\ww/\di/\co/\st in
 {0/{x}/{y}/{w}/{1}/Blue/{Original cuboid},
  7.0/{yw}/{wx}/{xy}/{\sqrt Z}/Teal/{Scaled reciprocal}}{
\begin{scope}[xshift=\h cm]
\node[font=\small\bfseries,text=\co] at (3,3.27) {\st};
\coordinate (o) at (.68,.35);
\coordinate (p) at (4.24,.35);
\coordinate (q) at (5.31,1.15);
\coordinate (r) at (1.75,1.15);
\coordinate (u) at (.68,2.03);
\coordinate (v) at (4.24,2.03);
\coordinate (a) at (5.31,2.83);
\coordinate (b) at (1.75,2.83);
\fill[\co!8] (o)--(p)--(v)--(u)--cycle;
\fill[\co!15] (u)--(v)--(a)--(b)--cycle;
\fill[\co!23] (p)--(q)--(a)--(v)--cycle;
\draw[densely dashed,Ink!60] (o)--(r)--(b) (r)--(q);
\draw[thick,\co] (o)--node[below,text=Ink] {$\xx$} (p)
 -- node[below right,text=Ink] {$\yy$} (q)--(a)--(b)--(u)
 --node[left,text=Ink] {$\ww$} (o) (u)--(v)--(a) (v)--(p);
\draw[Rust,line width=1.4pt] (o)--node[pos=.51,fill=white,inner sep=2pt] {$\di$} (a);
\fill[Rust] (o) circle(1.5pt) (a) circle(1.5pt);
\end{scope}}
\draw[->,thick,Ink] (5.72,1.62)--(7.12,1.62);
\node[font=\footnotesize,anchor=south] at (6.42,1.66) {$xyw$};
\node[fill=PaleBlue,inner sep=5pt,text=Ink] at (3,-.68) {$X+Y+W=1$};
\node[fill=PaleTeal,inner sep=5pt,text=Ink] at (10,-.68) {$XY+YW+WX=Z$};
\node[text=Rust] at (6.48,-1.48)
 {$\displaystyle\frac1A=\frac{Z}{XYW}=\frac1X+\frac1Y+\frac1W$};
\end{tikzpicture}
\caption{The diagonals marked in red impose different square
conditions. Multiplying the reciprocal edges by $xyw$ gives the
right-hand model. The reciprocal before scaling has squared body
diagonal $1/A$. This identity controls every real boundary point
in the proof of Theorem~\ref{main:hasse}.}\label{fig:box}
\end{figure}

Theorem~\ref{main:boxes} allows the fields to vary. It does not
decide whether a perfect cuboid exists over $\Q$. Bremner
\cite{Bremner} proves existence over some field of each degree at
least two and over infinitely many cubic fields. The surface of
Stoll and Testa \cite{Stoll} is the projective model of the first
six roots. Our extra square condition changes the curves of low
genus on its open part.

\begin{maintheorem}\label{main:curves}
Every irreducible complex curve on $\DD$ has geometric genus at
least two. If the points of $\BB$ over a number field $K$ are
not Zariski dense, then $\DD(K)$ is finite.
\end{maintheorem}

The first assertion uses Sato's Theorem~2 \cite{Sato}. The second
needs only non-density on the ordinary cuboid surface. We state
that input explicitly to separate it from the unconditional
local and global counts below.

Define $A=XYW/Z$ and take $t\ne0,1,-1$. Over $\DD$ put
\begin{equation}\label{eq:two}
    \VV_t:\quad b^2=1-t^2/A,\qquad
    \TT_t:\quad b^2=1-t^2/A,\quad c^2=1+X^2.
\end{equation}
On these open surfaces we omit the zeros of all radicands.
We use $V_t,T_t$ for smooth projective models. The identity $t=\sqrt A\sqrt{1-b^2}$ connects these equations
to orthogonality in dimension three. Indeed two unit vectors
$(\sqrt A,\sqrt{1-A},0)$ and $(t/\sqrt A,0,b)$ have inner product
$t$, and $(1-A)Z=(1-X)(1-Y)(X+Y)$ gives the missing root. The extra condition on $c$ lets us count
failures of the Hasse principle without any non-density hypothesis.
\newpage
\medskip

Let $K$ have a real embedding. Let $\delta_K$ be the density of
rational primes $p\equiv3\bmod4$ having at least one place of odd
residue degree in $K$. Count reduced $t=u/v\in\Q$ with $v>0$,
$t\ne0,\pm1$ and height $\HH(t)=\max(|u|,v)\le B$.
Write $N_{T,K}(B)$ for the number for which $T_t$ has points over
every completion of $K$, and define $N_{V,K}(B)$ similarly.

\begin{maintheorem}\label{main:hasse}
Both families consist of geometrically integral surfaces of
general type. For $D=T,V$ one has
\[
             N_{D,K}(B)\sim C_{D,K}\frac{B^2}{(\log B)^{3\delta_K}},
                      \qquad C_{D,K}>0 .
\]
For $T$ the proportion of these parameters with no $K$-point
tends to one. Over $\Q$ every $T_t$ lacks a rational point and
$\delta_{\Q}=1/2$. The same density-one conclusion holds for
$V$ if $\DD(K)$ is finite. In each assertion counting geometric
birational classes instead of parameters preserves the order
of growth of the number of failures.
\end{maintheorem}

The local criterion at large primes explains the three factors
of $\delta_K$. A prime counted by $\delta_K$ must divide none
of $v,v-u,v+u$. The analytic input for the simultaneous count
is Theorem~1.9 of Loughran and Matthiesen \cite{LM}.

\section{Squaring the edges and varying the field}\label{sec:degree}

We first treat the covers together. Let $\epsilon=0$ or $1$.
Given $m$ elements $t_j\in K^\times$ with distinct squares
different from one, take $\DD$ and adjoin the $m$ roots
$\sqrt{1-t_j^2/A}$, and also $\sqrt{1+X^2}$ if $\epsilon=1$.
Write $D_{\epsilon,\boldsymbol t}$ for the open surface where
these radicands are nonzero. Here $K$ can be any number field.
For $m=0$ the list is empty.

\begin{theorem}\label{thm:degrees}
Fix a finite set $S$ of finite places of $K$. There are
neighbourhoods of zero in the completions at $S$ and at all real
places such that, whenever every $t_j$ belongs to them, the
surface $D_{\epsilon,\boldsymbol t}$ has a Zariski dense sequence
of points of degree $2^{2+m+\epsilon}$ over $K$. The squared
edges and the three face diagonals can be rational. The fields
of the points are multiquadratic over $K$, completely split at
the specified places and all real places, and successively
linearly disjoint even after adjoining any given finite extension
of $K$ to the preceding fields.
\end{theorem}

\subsection*{Two elliptic curves}
To economize on square roots, require $X,1-X,Y,1-Y,X+Y$ to
be rational squares. We first fix $X$ and vary $Y$. Then
we interchange their roles. The issue is that the second
elliptic curve must still have positive rank.

For a rational square $0<r<1$ consider the elliptic curve
\[
                E_r:\quad h^2=s(s+1)(s-r).
\]
If $P$ has infinite order, then for any nonzero integer $n$ the
point $(0,0)+2nP$ has
\[
                -s,\qquad 1+s,\qquad r-s
                   \quad\text{all rational squares}.
\]
Indeed, at a double the three factors $s,s+1,s-r$ are squares.
Evaluate the equation for intersection of the tangent line with
the cubic at the three roots of the cubic. Translation by $(0,0)$
sends $s$ to $-r/s$, proving the assertion.
In particular $-s$ can be made arbitrarily small and nonzero at
any finite list of rational places, including infinity. Take
differences of a convergent subsequence of multiples in the
compact product of the local groups. The same argument gives
infinitely many multiples arbitrarily close to any fixed multiple.

Start with $r=9/25$ and
\[
             y=360/481,\qquad u=319/481,\qquad v=2307/2405.
\]
Here $1-y^2=u^2$ and $r+y^2=v^2$. Thus
$P=(-y^2,yuv)$ lies on $E_r$. On scaling the coordinates by
$25,125$ the cubic has integral roots $0,-25,9$ and the first
coordinate remains nonintegral. Nagell--Lutz \cite[Ch.~II]{ST}
gives infinite order. Use $X=-s$ at the translates of even
multiples just constructed. Require $X$ small at $5$, at all
rational places below the test places and at infinity. In
particular the denominator of $X$ is prime to $5$.

On $E_X$ there is now a rational point $P_X$ with $s=-9/25$,
since $9/25+X$ is a square. Clearing the denominators of the
cubic by a scaling prime to $5$ keeps this coordinate nonintegral.
Nagell--Lutz applies again. Taking $Y=-s$ on $(0,0)+2nP_X$
yields the five required squares.

\subsection*{The open conditions}
Choose one such $X_0$ and then a sufficiently small nonzero
$Y_0$ by this procedure. Locally $W$ is close to $1-X_0$ and
$Z$ to $X_0(1-X_0)$. Both are nonzero squares locally, as is
$1+X_0^2$ since $X_0$ was small. Arrange positivity at infinity.
The same conditions hold for $(X,Y)$ in a product of small
neighbourhoods about $(X_0,Y_0)$. Since $A$ remains close to a
fixed nonzero value, we can choose neighbourhoods of zero for the
$t_j$ which make all remaining radicands nonzero local squares.

There are infinitely many first coordinates $X$ in these
neighbourhoods, each with infinitely many second coordinates
$Y$ there. Indeed keep the multiple defining $Y_0$ fixed while
varying $X$ close to $X_0$. Its $s$-coordinate is a rational
function of $X$, since changing the sign of $P_X$ preserves that
coordinate. Then vary the multiple on $E_X$ by recurrence in
the local groups.

\subsection*{Keeping the degrees and the disjointness}
Set $T_j=t_j^2$ and
\[
           L_j=XYW-T_j Z=(X-T_j)Y(1-X-Y)-T_jX(1-X).
\]
Over algebraically closed constants the radicands in the function
field are independent modulo squares. To verify this, treat
$Y$ first. The polynomials
\begin{equation}\label{eq:polys}
               Y,\quad1-Y,\quad W,\quad X+Y,\quad Z,\quad L_j
                         \quad(1\le j\le m)
\end{equation}
are pairwise coprime and squarefree outside finitely many $X$.
The discriminants of the quadratics in $Y$ are
\[
        (1-X)(1+3X),\qquad
        (X-T_j)(1-X)((X-T_j)(1-X)-4T_j X).
\]
At $Y=0,1-X$ one has $Z=X(1-X)$ and $L_j=-T_j Z$.
At $1,-X$ one has $Z=-X^2$ and $L_j=(T_j-1)X^2$.
A common zero of two distinct $L_j$ would force $Z=XYW=0$.
Thus valuations at the distinct roots give independence, using
$1-T_j/A=L_j/(XYW)$. Finally $X,1-X,1+X^2$ have separate
simple zeros. This proves geometric integrality as well.

Fix a finite extension $M/K$. If the extra root is wanted,
discard $X$ for which $1+X^2$ is a square in $M$. There are
only finitely many among our first coordinates. On $E_{9/25}$,
with $s=-X$, the double cover adjoining this root branches
over $X=\pm i$, away from the branch values of the map by $s$.
Its smooth projective model has genus greater than one by
Riemann--Hurwitz. Apply Faltings' theorem \cite{F} over $M$.

For any remaining $X$ outside the finite exceptional set, enlarge
$M$ by the extra root if present. On $E_X$ with $s=-Y$ consider
the functions
\begin{equation}\label{eq:remain}
                 W,\quad Z,\quad 1-T_j/A\quad(1\le j\le m).
\end{equation}
Every nonempty product has a simple zero on this elliptic curve.
For a product involving $j$ use a root of $L_j$. Otherwise
use a root of $Z$ or $W$. All these zeros avoid the branch
values $0,1,-X,\infty$ in the $Y$-line.
Each corresponding double cover therefore has genus greater than
one. Faltings' theorem excludes only finitely many $Y$ before all
the displayed square classes are independent over the enlarged
field.

This proves the claimed degree even after base change to $M$.
To get the sequence, at each stage include the preceding fields
in $M$ and avoid the next proper closed set in an enumeration
over $\overline{\Q}$. The projection to the plane is finite
over the given open set, so avoiding its image is possible by the
two infinite choices above. This proves Theorem~\ref{thm:degrees}.
Taking $K=\Q$, $m=\epsilon=0$ gives Theorem~\ref{main:boxes},
since $\sqrt W$ already generates the field of the first cuboid.

\section{Curves and projective models}\label{sec:curves}

\begin{proof}[Proof of Theorem~\ref{main:curves}]
The finite projection to $\BB$ sends a curve of genus at most
one to another such curve. By Sato's classification
\cite[Theorem~2 and \S6]{Sato}, the only possibilities meeting
this open set are elliptic curves over the lines
\[
                          X=Y\qquad\text{or}\qquad X=-1,
\]
up to permutation of $X,Y,W$. The conics and the remaining
elliptic curves have a zero edge, face diagonal or body diagonal.

On $X=Y$ one has $Z=X(2-3X)$. Its simple zero $X=2/3$ lies
away from all six branch lines in the affine plane.
On $X=-1$ one has $Z=-2+Y(2-Y)$, with simple zeros
$Y=1\pm i$, again away from all six lines. Every elliptic
component above the corresponding line meets the indicated
fibre, and the map to the line is unramified there since the
cover of the plane is \'etale there. Thus adjoining $\sqrt Z$
gives a ramified double cover on the normalization of each
component. Riemann--Hurwitz excludes genus at most one.

Under the stated non-density hypothesis the points of $\DD(K)$
are contained in a proper closed subset, since the projection
is finite over the open set $Z\ne0$. Pass to a finite extension
defining each geometric curve component and apply Faltings'
theorem to its normalization. There are only finitely many
singular points to add.
\end{proof}

\begin{theorem}\label{thm:models}
The smooth projective models of the surfaces
$D_{\epsilon,\boldsymbol t}$ are of general type. For either
of the one-parameter families $V$ and $T$, each geometric
birational class occurs for a bounded number of parameters,
with a bound independent of the class.
\end{theorem}
\begin{proof}
The minimal resolution of the ordinary cuboid surface is of general
type with canonical square $16$ \cite[\S2]{Stoll}. The covers
are generically finite and separable, so pullback of pluricanonical
forms after resolution proves the first assertion.

For $m=1$ normalize the projective plane in the function field.
The branch divisor is supported on the six lines, the line at
infinity, the conic $Z=0$, the cubic $L_1=0$ and possibly the
two lines $1+X^2=0$. Its degree is at most $14$. Every
ramification index along the branch divisor is two. Thus on the
regular locus the canonical class is the pullback of a rational
divisor of degree at most $-3+14/2=4$, by the ramification
formula. The twice canonical divisor is Cartier on the normal
model, since the formula holds in codimension one. Even
pluricanonical forms on a resolution restrict to the regular
locus and extend as sections of those line bundles across
codimension two by normality. The degree of the plane cover is
at most $512$, so the canonical volume is at most $512\cdot4^2$.
Here one can compute the leading dimension of sections after
pushing forward to the plane, where the generic rank is the
covering degree.

By Hacon, McKernan and Xu \cite[Theorem~1.1]{HMX}, the orders
of the geometric birational automorphism groups are uniformly
bounded. Forgetting $b$ in \eqref{eq:two} gives a quadratic
extension of the fixed function field of
$D_{\epsilon,\varnothing}$. The resulting extensions over this
fixed field are distinct for distinct $t^2$, by the independence
proved in \S\ref{sec:degree} with two parameters. In one
birational class there are only boundedly many involutions.
For each, identification of its fixed field with the given field
has at most as many choices as the order of the birational
automorphism group of the fixed surface. That surface is also of
general type. This gives the uniform bound, allowing both signs
of $t$.
\end{proof}

\subsection*{Which boundary points can be rational?}
Use the projective closure of the graph of all coordinates and
radicals, including $A$, in a product of projective lines.
Resolve the boundary, leaving the open surface unchanged.
Existence of points over any field of characteristic zero here
is independent of the smooth projective model, by resolving
birational maps of smooth surfaces by point blowups.

\newpage \begin{lemma}\label{lem:boundary}
If $K$ has a real embedding, any $K$-point of $V_t$ gives a
point of $\DD(K)$ with $1-t^2/A$ a square, possibly zero.
For $T_t$ the point also has $1+X^2$ a square.
\end{lemma}
\begin{proof}
At a real embedding a smooth real point is a limit of real
points of the open set by the implicit function theorem.
On those points, Figure~\ref{fig:box} gives
\begin{equation}\label{eq:bounds}
 0<t^2<A=\frac1{1/X+1/Y+1/W}\le\min(X,Y,W),\qquad A\le1/9,
\end{equation}
using $X+Y+W=1$. All coordinates remain finite and each of
$X,Y,W$ stays positive in the limit. Hence $Z>0$ there as
well. Only $b$ can vanish. The finite values at a $K$-point
belong to $K$.
\end{proof}

\section{Local points}\label{sec:local}
In a local field of characteristic zero, existence of points on a
smooth projective model is equivalent to existence on the smooth
open set. Indeed the same implicit function argument works over
each completion. We use the open equations below.

\begin{lemma}\label{lem:places}
Let $t\ne0,\pm1$. For both families the following hold.
\begin{enumerate}
\item At every place, all sufficiently small $t$ work. At a
place containing a square root of $-1$, every $t$ works.
\item At an odd place with residue field $k$ of order
$q>10^6$ and $-1$ nonsquare, local solubility is equivalent to
$t$ integral and $\bar t\notin\{1,-1\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose small nonzero squares $X,Y$, first $X$ and then $Y$
sufficiently small relative to $X$. The quantities $1-X,1-Y,W$
and $1+X^2$ are close to one. Also $X+Y$ and $Z$ are close
to the nonzero squares $X$ and $X(1-X)$. With $X,Y$ fixed,
$t$ sufficiently small gives the last root. If $-1$ is a square
we can instead, for fixed $t$, make $A/t^2$ small and use
$1-t^2/A=(-t^2/A)(1-A/t^2)$.

For necessity in (2), a sum of two squares has valuation the
smaller of the two valuations since there is no cancellation
on reduction. Thus $X,Y,W$ are integral, using each edge and
the opposite face diagonal. Both $A$ and
\[
                      1-A=(1-X)(1-Y)(X+Y)/Z
\]
are squares. Write $a^2=A$ and $d^2=1-A$. The two vectors
\[
                        (a,d,0),\qquad(t/a,0,b)
\]
are integral units by the same argument. In particular $t$ is
integral. If $t$ reduces to $\pm1$ the two reductions agree
up to sign. Indeed the perpendicular plane of the first is
anisotropic, with orthonormal basis $(-d,a,0),(0,0,1)$.
This forces $A\equiv1$.

When all three squared edges are units, their pair sums are
units. The numerator of $1-A$ is then a unit and $Z$ is integral,
which precludes $A\equiv1$. With just one nonunit, $Z$ is a
unit and $A$ is a nonunit. With two nonunits, say $X,Y$, the
valuation of $Z=W(X+Y)+XY$ is $\min(v(X),v(Y))$, again making
$A$ a nonunit.

For sufficiency work over $k$, setting $T=\bar t^2$. Choose
$X$ with $X,1-X,1+X^2$ nonzero squares. Omit $X=T$ and
the zeros of the discriminants in \S\ref{sec:degree}, ignoring
$L_1$ when $T=0$. These are boundedly many exclusions. Indeed
for a list of $r$ pairwise coprime squarefree polynomials of
total degree $D$ the number of simultaneous nonzero squares is
at least
\[
                   q/2^r-(D-1)\sqrt q-D .
\]
Expand the product of $(1+\eta(f))/2$ for the quadratic character
$\eta$, use the Weil bound \cite[Theorem~5.41]{LN} on each
nonempty product, and omit all roots. This leaves a choice of
$X$ even after the exclusions. Next impose square conditions on
\eqref{eq:polys} in $Y$ with $T_1=T$, omitting $L_1$ for $T=0$.
The same discriminant and coprimality calculations work in odd
characteristic. Now $r\le6$ and $D\le8$, so the lower bound
is still positive. Hensel lifting gives all the required roots.
\end{proof}

\section{Counting rational parameters}\label{sec:count}

For a rational prime unramified in the normal closure of $K(i)$,
having a prime of odd residue degree in $K$ means that Frobenius
has an odd cycle on the embeddings of $K$. The condition
$p\equiv3\bmod4$ specifies its action on $i$. Chebotarev's theorem
gives the density $\delta_K$. Complex conjugation fixes a real
embedding and acts nontrivially on $i$, so $0<\delta_K\le1/2$.

Choose a finite set $S$ of rational primes containing the ramified
ones and all primes up to $10^6$. Write $\mathcal P$ for
the primes outside $S$ counted by $\delta_K$. Define $\rho(n)$
on positive integers to be one if no prime of $\mathcal P$
divides $n$, and zero otherwise. For a reduced fraction $u/v$
with $|u|<v$, solubility over every place outside $S$ and
infinity means precisely
\begin{equation}\label{eq:three}
                 \rho(v)\rho(v-u)\rho(v+u)=1 .
\end{equation}
Indeed the residue field contains $i$ unless $p$ is three
modulo four and the residue degree is odd. Now apply
Lemma~\ref{lem:places} to the latter places.

\subsection*{Fixed congruence conditions}
For a polygon in the height box $|u|<v\le B$ scaled from a
fixed polygon, and a fixed residue class of $(u,v)$ modulo
an integer supported on $S$, the count in \eqref{eq:three}
divided by
\[
                        R(B)=B^2(\log B)^{-3\delta_K}
\]
has a limit. Indeed $\rho$ is a nonnegative Frobenian
multiplicative function of mean $1-\delta_K$ in the terminology
of Loughran and Matthiesen \cite[Definitions~2.6--2.7]{LM}.
The three linear parts remain pairwise independent after
parametrizing the congruence class. Apply their Theorem~1.9,
triangulating the region if necessary. This first counts pairs
without the coprimality restriction.

For primitive pairs insert $\sum_{d\mid(u,v)}\mu(d)$. For each
fixed $d$ the congruence on the scaled pair is empty or another
fixed class, and the weight changes by a factor $\rho(d)$.
To pass to the limit, for $d\le\sqrt B$ the unrestricted count
in the scaled box is $O(R(B)/d^2)$ by the same theorem without
congruence conditions. For $d>\sqrt B$ the trivial total bound
is $O(B^{3/2})$. This proves convergence.

\subsection*{The finitely many remaining places}
We include the approximation argument since a fixed congruence
modulus at a place of bad reduction need not be given in advance.
At each rational prime in $S$, simultaneous solubility at the
places above it defines a subset of $\PP^1(\Q_p)$ whose boundary
is finite. Indeed over an open subset of the parameter line we
can use one smooth proper family with the indicated open surfaces
dense in each fibre. To obtain it, compactify and resolve over
the function field, spread out the projective equations and
the inclusion of the open set, then shrink the parameter line
for smoothness and geometrically integral fibres. This removes
only finitely many parameters. A smooth proper map on local
points has open and closed image by the implicit function theorem
and properness. Pull back to $\Q_p$ and intersect the finitely many
conditions. The same argument works at infinity, where the
open range is $0<|t|<1/3$ by \eqref{eq:bounds} and
$X=Y=W=1/3$.

For clarity we prove the uniform estimate needed near one
boundary point. For any fixed $p\in S$ and $k\ge1$, a projective
residue class modulo $p^k$ contributes at most
\begin{equation}\label{eq:tail}
                  O(p^{-k})R(B)+o_{p,k}(R(B))
\end{equation}
with the first constant independent of $k$. In one chart use
the weaker condition $u\equiv a v\bmod p^k$, interchanging
$u,v$ in the other chart. We may count in the full square
$[-B,B]^2$. For $\ell\in\mathcal P$ the forbidden three lines
modulo $\ell$ have density $g(\ell)=(3\ell-2)/\ell^2$.
Extend $g$ multiplicatively on squarefree products of these
primes. For such $d$, the number satisfying the congruence and
falling on the forbidden lines at every prime of $d$ is
\[
           4B^2p^{-k}g(d)+O_{p,k}(dB+d^2),
\]
by counting classes modulo $p^k d$.

Here is the elementary upper-bound sieve for these densities.
Set $D=B^{1/20}$ and
\[
             h(d)=\prod_{\ell\mid d}\frac{g(\ell)}{1-g(\ell)},
                     \qquad G=\sum_{d\le D}h(d),
\]
using only the squarefree products above. Choose weights by
descending inversion from
\[
              \sum_{\substack{d\le D\\r\mid d}}\lambda_d g(d)
                                =\mu(r)h(r)/G .
\]
Then $\lambda_1=1$ and $|\lambda_d|\le 1/g(d)\le d$. Majorize
the sifted indicator by the square of the sum of weights for
the products where the pair is forbidden at all prime factors.
The main coefficient is
\[
 \sum_{d,e}\lambda_d\lambda_e g([d,e])
  =\sum_r\frac1{h(r)}
      \left(\sum_{r\mid d}\lambda_d g(d)\right)^2=\frac1G,
\]
using $\sum_{r\mid n}1/h(r)=1/g(n)$. The total error is
$O_{p,k}(BD^6+D^8)$.

Finally $G\gg(\log D)^{3\delta_K}$. In the product of
$1+h(\ell)$ for $\ell\le D^c$ in $\mathcal P$, the weighted
mean of $\log d$ is $\sum g(\ell)\log\ell=O(c\log D)$.
Choose a fixed small $c>0$ to retain at least half the product
at $d\le D$. The product has the indicated order by the
Mertens estimate for Chebotarev sets, or by partial summation
of the prime number theorem for the fixed Galois extension.
This proves \eqref{eq:tail}.

Away from finitely many small projective balls about the boundary
points, compactness now gives a finite union of residue classes.
On primitive pairs these are ordinary congruence conditions.
Apply the preceding limit, then let the radii tend to zero in
\eqref{eq:tail}. This gives the claimed asymptotic with a
nonnegative constant.

\subsection*{Positivity}
Choose $M$ supported on $S$, divisible by high powers of all
its primes, and take $u=Mw$, $0<Mw<\eta v$, $0<v\le B$, with
$\eta>0$ sufficiently small. Add every prime in $S$ to the
excluded primes defining $\rho$, giving $\rho_0$. On
$v,v-Mw,v+Mw$ use $\rho_0$. This forces solubility everywhere
by Lemma~\ref{lem:places}, since $v$ is prime to $M$.
The leading constant before primitivity is positive by the
criterion in \cite[Theorem~1.9]{LM}. The integral witness is
$(w,v)=(0,1)$ and the open region has positive area.
Here primitivity means $(w,v)=1$. By homogeneity and the
same tail estimate for the M\"obius sum, its effect is the
positive factor $\prod_{\ell}(1-\rho_0(\ell)/\ell^2)$.
This completes the local count.

\section{Global points and failures of the Hasse principle}\label{sec:global}

\begin{lemma}\label{lem:base}
Let $K$ be a number field with a real embedding. There are only
finitely many points of $\DD(K)$ with $1+X^2$ a square.
Over $\Q$ there are none.
\end{lemma}
\begin{proof}
Over the $X$-line the three square roots of $X,1-X,1+X^2$
give a connected cover of degree eight with five branch points
$0,1,i,-i,\infty$, all of inertia order two. Its smooth
projective model has genus three by Riemann--Hurwitz.
Faltings' theorem leaves finitely many $X$. For each one
$0<X<1$ at the real embedding. The four roots of $Y,1-Y,W,X+Y$
over the $Y$-line give a connected cover of degree sixteen
with five distinct branch points $0,1,1-X,-X,\infty$, again
of inertia order two. Its genus is five. Independence in each
case follows from the separate simple finite zeros. Apply
Faltings' theorem again and recall that the remaining map is
finite.

Over $\Q$ the condition would give a nonzero rational $x$
with $1+x^4$ a square, contrary to Fermat's descent
\cite[Theorem~3.1]{Conrad}.
\end{proof}

\begin{theorem}\label{thm:globalcount}
Let $K$ have a real embedding. For $T$ let $\mathcal A$ consist
of the values of $A$ on the points in Lemma~\ref{lem:base}.
For $V$ use the values on $\DD(K)$, assuming this set of points
is finite. Write $G(B)$ for the number of rational parameters
of height at most $B$ giving a point over $K$ on the indicated
projective surface.
\begin{enumerate}
\item If $\mathcal A$ meets $\Q$, then $G(B)\sim cB$ for some $c>0$.
\item Otherwise $G(B)$ is bounded or
$G(B)\sim c(\log B)^{r/2}$ with $c>0$. Here $r$ is the largest
positive rational rank of the soluble genus-one curves
\eqref{eq:twist} below. The bounded case occurs precisely when
there is no such positive rank. In particular it holds if all
members of $\mathcal A$ have degree at least three over $\Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $T$ apply Lemmas~\ref{lem:boundary} and~\ref{lem:base}.
For $V$ use Lemma~\ref{lem:boundary} and the hypothesis that
$\DD(K)$ is finite. In either case a global point requires
\[
                        v^2-u^2/A\in K^2
\]
for one of finitely many nonzero $A$ in $K$. Here $K^2$ includes zero.
Conversely, away from the finitely many $t$ with $t^2\in\mathcal A$,
any such square gives a point of the open surface.

First let $A\in\Q$. The nonzero rational numbers that are squares
in $K$ occupy only finitely many rational square classes, since
each gives a quadratic subfield or the trivial extension. For each
representative $d$ count the rational points on the conic
\[
                         t^2/A+d s^2=1.
\]
If nonempty over $\Q$ its projective model is a rational curve,
and the function $t$ has degree two. The number of distinct
values of height at most $B$ is asymptotic to a positive multiple
of $B$. To see this, parametrize by coprime integers $a,b$.
The function is a quotient of integral binary quadratics without
a common projective zero. Their gcd on primitive pairs divides
a fixed nonzero resultant, by the two homogeneous B\'ezout
identities. Separate the possible gcd values by congruences
modulo the resultant. For each value $g$, the larger absolute
quadratic value is to be at most $gB$. This is a dilation by
$\sqrt B$ of a bounded region with piecewise smooth boundary.
Counting primitive lattice points in each fixed residue class
by M\"obius inversion gives a main term proportional to $B$
with error $o(B)$. The constant is positive in total since a
small disc satisfies both bounds even for $g=1$ before imposing
congruences, and every primitive pair in it contributes.
Divide by two for signs and two for the generic fibre.
Different square classes give disjoint parameters away from
$s=0$. The trivial class always gives a conic with a rational
point at $t=0$.

For distinct $A_1,\ldots,A_j$ consider simultaneous square roots
of $1-t^2/A_i$ on the $t$-line over a common normal number field.
This cover has degree $2^j$ and $2j$ distinct simple branch
values, all of index two. Its genus is $1+2^{j-1}(j-2)$.
For $j=2$ the number of parameters of height at most $B$ arising
from points over the fixed field is at most a power of
$1+\log B$. Indeed the curve has a point at zero, and the
height of $t$ bounds the canonical height by $O(1+\log B)$
by comparison of ample heights. Apply the Mordell--Weil theorem
and count lattice points for the positive definite height pairing
modulo torsion \cite[Ch.~VIII]{Sil}. For $j=3$ use Faltings'
theorem.

The two-root bound controls overlaps between distinct rational
$A$ and bounds the contribution from each quadratic $A$, since
a rational parameter passes the square test for every conjugate
in a normal closure. Three conjugates give the bounded case.
This proves (1).

It remains to count the quadratic contributions when there is
no rational $A$. Fix $E=\Q(A)=\Q(\sqrt D)$ of degree two.
Choose representatives $d\in E^\times$ of the finite kernel
of $E^\times/E^{\times2}\to K^\times/K^{\times2}$, using
the intermediate quadratic extensions of $E$. Write
\begin{equation}\label{eq:twist}
              d(l+m\sqrt D)^2=h^2-t^2/A
              \quad\text{in }E,\qquad (l:m:h:t)\in\PP^3_{\Q}.
\end{equation}
Equate the two rational coefficients. Over the algebraic closure
the linear forms $l\pm m\sqrt D$ are independent coordinates,
and the two squares give precisely the double covers for
$A$ and its conjugate. Their branch pairs are disjoint, so
the intersection is a smooth geometrically integral genus-one
curve. The parameter map $t/h$ has degree four. At a rational
parameter away from the branch values each nonempty rational
fibre has two points, since a nonzero element has exactly two
square roots in $E$.

If the conjugate of $A$ is also on the list, transfer its twists
by conjugation in $E$ and keep each square class once. Different
classes for the same $A$ have disjoint parameter sets away from
branch points. Distinct conjugate pairs have only finitely many
common parameters by the three-root calculation. We may therefore
sum the leading terms from the individual curves.

Take a rational point as origin on each soluble curve. Rank
zero gives a finite set. In positive rank $r$ the logarithmic
height of the parameter is
\[
              4\widehat h(P)+O(1+\sqrt{\widehat h(P)}).
\]
Indeed subtract four times the origin from the pole divisor.
The resulting degree-zero class is represented by a difference
of two points. Its height has the indicated error by translation
and Cauchy--Schwarz for the height pairing. Thus the height ball
on the free part lies between ellipsoids of radii
$\frac12\sqrt{\log B}+O(1)$ with the two signs of the error.
Counting lattice points, multiplying by the torsion order and
dividing by two gives a positive constant times $(\log B)^{r/2}$
asymptotically. Taking the largest rank proves (2).
\end{proof}

For example the point following Theorem~\ref{main:boxes} has
rational $A$ and $1+X^2=706/625$. Over the totally real field
obtained by adjoining the three square roots of $589,63917872321$
and $706$, the linear alternative occurs for $T$.

\begin{proof}[Completion of the proof of Theorem~\ref{main:hasse}]
By Theorem~\ref{thm:globalcount} the global count is $O(B)$.
Consequently the globally soluble parameters have density zero
relative to the local count. Theorem~\ref{thm:models} gives
the assertion about geometric birational classes.
\end{proof}

In particular, one may impose fixed small neighbourhoods of
zero at any finite list of places and still obtain the same
order of growth of failures for $T$. Enlarge $S$ and increase
$M$ in the positivity argument. With neighbourhoods chosen
as in Theorem~\ref{thm:degrees}, every such fibre has a
Zariski dense set of points over successively linearly disjoint
extensions of degree sixteen splitting at the listed places.

\begin{question}
Is there a nondegenerate perfect cuboid over the rationals for
which the cuboid with reciprocal edges is also perfect?
\end{question}
A positive answer gives a rational perfect cuboid. A rational perfect cuboid would meet the first six square
conditions. The remaining test is whether $XY+YW+WX$ is a
rational square for some such cuboid.

\end{document}